\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,vmargin=1.02in]{geometry}
\usepackage{graphicx,xcolor,caption,fancyhdr}
\definecolor{Ink}{HTML}{25353C}
\definecolor{Evergreen}{HTML}{00686B}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Static heat traces and the shortest loop distinguishing two flat connections},pdfauthor={Mark Gladden - Astra 6.2 Ultra},pdfsubject={Spectral theory},pdfkeywords={Heat trace, flat connections, Brownian loops, holonomy characters, length spectrum, scalar potentials, Schatten norms}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\dist}{dist}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}

\newcommand{\scal}{\mathrm{sc}}
\newcommand{\diff}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cV}{\mathcal V}
\newcommand{\one}{\boldsymbol 1}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Static heat traces and the shortest loop distinguishing two flat connections}
\author{Mark Gladden - Astra 6.2 Ultra\\[3pt]\small EQP.ai research laboratory}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  \vspace*{0.6\baselineskip}
  \parbox{0.80\linewidth}{\centering\LARGE\color{Ink}\@title\par}\par
  \vspace{1.05\baselineskip}
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}
  \vspace{0.25\baselineskip}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Two equal-rank flat unitary connections on a known closed Riemannian manifold can have identical unperturbed heat traces even when their holonomies differ. Let $D(t)$ be the supremum over smooth real static potentials of the absolute heat-trace difference, divided by the rank and the scalar heat trace at the same potential. If $\ell$ is the shortest loop length distinguishing the real parts of their characters, then $4t\log D(t)\to-\ell^2$ as $t\downarrow0$. The upper bound allows arbitrarily strong, temperature-dependent traps. For each rank and positive amplitude budget, the maximum over one finite library of bounded potentials, fixed before either connection is known, attains the rate up to powers of $t$. Joint visits to selected neighborhoods distinguish competitors of equal length. Given exact scalar weights for individual loop classes, the raw trace curves of one connection recover its real character parts by ascending length. A single finite sum of Laplace eigenfunctions also attains the exponent when sampled on a growing amplitude grid. These are exact-data statements, not stable reconstructions from noisy traces.
\end{abstract}

\section{The first distinguishing length}

On a circle of circumference $L$, flat line bundles are indexed by a phase $\theta$. The free heat trace is
\[
 Z_\theta(t,0)=\frac{L}{\sqrt{4\pi t}}
     \sum_{n\in\mathbb Z}e^{-n^2L^2/(4t)}e^{in\theta}.
\]
The first relative signal between phase zero and a nontrivial phase is
$2(1-\cos\theta)e^{-L^2/(4t)}(1+o(1))$. It costs a full winding to see the phase. Two difficulties are hidden by this example. On a square torus the traces for phases $(\theta,0)$ and $(0,\theta)$ coincide by coordinate exchange. There are windings that distinguish the phases, but their signed contributions cancel. In the opposite direction, a designer can choose a scalar potential afresh for every $t$ and concentrate the equilibrium law strongly. Why should the free kinetic cost still be an upper bound on the signal? Normalization and the requirement that the potential be static are both essential.

Let $M$ be smooth, compact, connected and without boundary, with a known Riemannian metric and dimension $d\ge1$. Let $\rho,\sigma:\pi_1(M)\to U(r)$, $1\le r<\infty$. Write $\Delta_\rho=\nabla_\rho^*\nabla_\rho$ on the associated flat Hermitian bundle. For a smooth real function $V$ on $M$ put
\[
 Z_\rho(t,V)=\Tr e^{-t(\Delta_\rho+V)},\qquad
 Z_\scal(t,V)=\Tr e^{-t(\Delta+V)},\qquad t>0,
\]
where $\Delta$ acts on scalar functions. We use the same $V$ on every fiber and throughout the heat interval. Write $c$ for a free homotopy class modulo reversal, equivalently a conjugacy class modulo inversion. Define
\[
 \chi_\rho(c)=r^{-1}\Re\Tr\rho(c),\qquad
 h(c)=\chi_\rho(c)-\chi_\sigma(c),\qquad
 L_c=\inf_{[x]=c}\operatorname{length}(x).
\]
It suffices to take the infimum over smooth loops. We denote by $\ell$ the infimum of $L_c$ over $h(c)\ne0$, with $\inf\varnothing=\infty$. Set $A_c=L_c^2/4$ and $A=\ell^2/4$. The observable is
\[
 \diff_t(V)=\frac{\abs{Z_\rho(t,V)-Z_\sigma(t,V)}}{r Z_\scal(t,V)},
 \qquad D(t)=\sup_{V\in C^\infty(M,\R)}\diff_t(V).
\]
There is no common bound on the size, oscillation or derivatives of the potentials in this supremum.

\begin{theorem}[Finite static measurements]\label{main}
Given $M,r$ and $B>0$, there exists a finite family $\cV\subset C^\infty(M,[0,B])$, independent of $\rho,\sigma,t$, with the following property. For every pair with $\ell<\infty$, some $c_0,C>0$ and $p,N\ge0$ satisfy, for all sufficiently small $t$,
\begin{equation}\label{bracket}
 c_0 t^p e^{-A/t}\ \le\ \max_{V\in\cV}\diff_t(V)
 \ \le\ D(t)\ \le\ C t^{-N} e^{-A/t}.
\end{equation}
In particular $4t\log D(t)\to-\ell^2$, with the same limit for the finite maximum. A design based instead on a finite length ceiling $L$ works at all ranks for pairs with $\ell\le L$. If $\ell=\infty$, every contrast vanishes for every $t>0$.
\end{theorem}

The signal is controlled by a length of the \emph{pair}, not necessarily the systole of $M$. The maximizing member of the bounded library can depend on the pair and on $t$. The polynomial bracket yields an error $O(t\abs{\log t})$ in $-4t\log D(t)$ as an estimate of $\ell^2$, for a fixed distinguishable pair. No positive separation constant uniform over nearly equal characters is intended. The tags also recover the real character of a connection on each designed length shell from exact trace curves (Theorem~\ref{peel}). In a different design one bounds the spatial bandwidth while using more scalar strengths as $t$ decreases (Theorem~\ref{oneshape}). Neither conclusion assumes simple length spectrum, negative curvature, isolated closed geodesics, or embedded minimizing loops.

\paragraph{Proof strategy.}
We first bound joint checkpoint probabilities for a root-integrated scalar Gibbs loop. Choosing a Schatten exponent for each arc cancels the full scalar partition function, even for a very deep well. A compactness argument and a polygon cover turn this into a polynomially accurate upper bound in each length range. For the converse we design neighborhoods along a single minimizer whose joint visitation excludes every opposing minimizer on the same length shell. Alternating raw traces implement this visitation test. Shorter classes can be subtracted, but in a first difference they vanish without subtraction. Finally, spatial occupation extrema and real interpolation give an alternative to compactly supported tags.

\paragraph{Relation to earlier work.}
The relation between thermal winding and flux is classical, as illustrated by Nelson and Stern~\cite{nelson}. Covariant loop identities also occur on graphs~\cite{kassel}. Cohen's matrix exponential inequalities~\cite[Theorem 2]{cohen} precede the singular-value comparison used here, and the off-diagonal Gaussian cost is familiar from Davies--Gaffney estimates~\cite{coulhon}. Hsu~\cite[Theorem 2.2]{hsu} gives a large-deviation principle for a free Brownian bridge with fixed endpoints. Our upper bound concerns an integrated trace law, uniformly over changes of the static potential. The inclusion--exclusion operation on local scatterers and its shortest visiting paths appear explicitly in Schaden~\cite[Sec.\ 3, Eqs.\ (12)--(18)]{schaden}. Relative traces and cancellations of obstacle trajectories are also studied in~\cite{fs,hsw}. Here we choose the locations so that a signed holonomy contribution survives even when several classes have the same least length. Studies of geodesic holonomy data~\cite{cekic}, flux in spectral asymptotics~\cite{eskin} and homological lengths from graph Bloch spectra~\cite{rueck} give related inverse problems with different data. Our conclusions use many scalar measurements on a known manifold and concern real characters only.

\section{What a static scalar potential can do to a loop}

Write $\cL=C(\R/\mathbb Z,M)$ with the uniform topology, and let $P_{t,V}$ be the root-integrated duration-$t$ scalar Brownian loop measure, tilted by $e^{-t\int_0^1 V(x(u))\,du}$ and normalized to a probability. The Brownian generator is $-\Delta$. Time in $\cL$ is rescaled to $[0,1]$. In particular the unweighted measure before normalization has mass $Z_\scal(t,0)$. Its basepoint density is the scalar diagonal heat kernel, and its conditional law is the bridge back to the same point. Write $P_t=P_{t,0}$. The scalar Feynman--Kac formula gives
\[
 \frac{Z_\scal(t,V)}{Z_\scal(t,0)}
 =\E_{P_t}\exp\left(-t\int_0^1 V(x(u))\,du\right).
\]
Lifting the scalar Brownian bridge to the universal cover separates paths by their deck endpoint. In the heat kernel on the flat bundle each such term is multiplied by the corresponding unitary holonomy. Equivalently this is bundle Feynman--Kac with parallel transport, which for a flat bundle depends only on the homotopy class. The sum is absolutely integrable since the trace factor has absolute value at most $r$. Reversal interchanges a class and its inverse, preserving the scalar weight. Consequently
\begin{equation}\label{char}
 \frac{Z_\rho(t,V)}{r Z_\scal(t,V)}
 =\E_{P_{t,V}}\chi_\rho([x]),\qquad
 \diff_t(V)=\abs{\E_{P_{t,V}}h([x])}.
\end{equation}

\begin{lemma}[Normalized checkpoint bound]\label{cylinder}
Let $B_1,\ldots,B_m$ be Borel sets at distinct cyclically ordered checkpoints $u_1,\ldots,u_m$. Let $a_j>0$ be the time fraction from $u_j$ to $u_{j+1}$, with cyclic indexing and $\sum a_j=1$. For every smooth real $V$,
\begin{equation}\label{cyl}
 P_{t,V}\{x(u_j)\in B_j\ \forall j\}
 \le \exp\left(-\frac1{4t}\sum_{j=1}^m
                  \frac{\dist(B_j,B_{j+1})^2}{a_j}\right).
\end{equation}
\end{lemma}
Figure~\ref{fig:checkpoint} compares the geometric bound with finite-grid checkpoint masses.
\begin{figure}[!b]
\centering
\includegraphics[width=\linewidth]{figures/checkpoint.pdf}
\caption{On $\R/\mathbb Z$, $B_1=[-0.10,0.10]$ and $B_2=[0.40,0.60]$ are centered at the minima of $V(x)=\lambda(1-\cos 4\pi x)$ for $\lambda>0$. Their gap is $0.30$. At $t=0.08$ the continuum bound is $\exp[-0.30^2/(4t\cdot0.37\cdot0.63)]$. Dots show 200-mode estimates, counting both endpoints of each arc. The estimates for $\lambda=0,25$ reverse order at 100 modes; these grids do not establish which continuum mass is larger.}
\label{fig:checkpoint}
\end{figure}
\begin{proof}
Fix $H=\Delta+V$ and list its eigenvalues $\lambda_1\le\lambda_2\le\cdots$, counting multiplicity. For real Lipschitz $f$, $L=\norm{df}_\infty$, $b\in\R$ and $s>0$, set $T_s=e^{bf}e^{-sH}e^{-bf}$. We first show, for each $1\le q<\infty$,
\begin{equation}\label{ideal}
 \norm{T_s}_q\le e^{s b^2 L^2}\big(\Tr e^{-qsH}\big)^{1/q},
\end{equation}
where the norm on the left is the Schatten norm. On the antisymmetric subspace of $L^2(M^k)$ take $K=\sum_{i=1}^{k}H_i$ with quadratic form $Q$. Products of eigenfunctions, antisymmetrized, show that $\inf\operatorname{spec}K=\Lambda_k=\sum_{i=1}^k\lambda_i$. Put $\Phi=\sum_{i=1}^k f(x_i)$, so $\abs{\nabla\Phi}^2\le kL^2$. For antisymmetric initial data $v$, let $y(u)=e^{-uK}e^{-b\Phi}v$ and $w(u)=e^{b\Phi}y(u)$. For $u>0$, $y(u)$ belongs to the operator domain and $e^{2b\Phi}y(u)$ belongs to the form domain. The weak product rule gives
\begin{align*}
 \tfrac12\tfrac{d}{du}\norm{w(u)}_2^2
 &= -\Re Q(y(u),e^{2b\Phi}y(u))\\
 &= -Q[w(u)]+b^2\int_{M^k}\abs{\nabla\Phi}^2\abs{w(u)}^2
 \le(-\Lambda_k+kb^2L^2)\norm{w(u)}_2^2.
\end{align*}
The scalar potential terms are identical in both forms. Integration first from positive time, then strong continuity at zero, bounds $\norm{\bigwedge^k T_s}$ by $e^{-s\Lambda_k+ks b^2 L^2}$. Here the exterior power is the restriction of the tensor product to the antisymmetric sector. Its norm is the product of the first $k$ singular values of $T_s$.

For completeness, put $x_i=\log s_i(T_s)$ and $y_i=-s\lambda_i+s b^2 L^2$, both ordered decreasingly. Injectivity and compactness give finite $x_i$ tending to $-\infty$. The preceding partial-sum inequalities imply, for every $a\in\R$,
\[
 \sum_i(x_i-a)_+
 =\max_{k\ge0}\Big(\sum_{i=1}^kx_i-ka\Big)
 \le\sum_i(y_i-a)_+.
\]
Integration against $q^2 e^{qa}\,da$ and Tonelli give $\sum_i e^{qx_i}\le\sum_i e^{qy_i}$, since $q^2\int_{-\infty}^x(x-a)e^{qa}\,da=e^{qx}$. This proves~\eqref{ideal}, including $q=1$.

Let $P_E$ denote multiplication by $\one_E$. For nonempty $E,F$, choose $f=d(\cdot,F)$ and $b=d(E,F)/(2s)$, where $d(E,F)=\dist(E,F)$. From $P_Ee^{-sH}P_F=P_Ee^{-bf}T_s e^{bf}P_F$ we obtain
\[
 \norm{P_Ee^{-sH}P_F}_q
 \le e^{-d(E,F)^2/(4s)}\big(\Tr e^{-qsH}\big)^{1/q}.
\]
Empty sets give a zero event. The unnormalized cylinder mass is
$\Tr\prod_j P_{B_j}e^{-t a_j H}$ by the Markov property and Feynman--Kac. Cyclicity permits the root at the first checkpoint. Duplicating each projection at its seam gives the same trace of the product of $P_{B_j}e^{-t a_j H}P_{B_{j+1}}$ by idempotence and cyclicity. Apply Schatten H\"older with $q_j=1/a_j$. All the traces on the right now have the same time $q_jta_j=t$ and the same $H$. Their product with powers $a_j$ is precisely $Z_\scal(t,V)$. Division proves~\eqref{cyl}. This is an inequality at fixed $t,V$, with no leftover factor depending on $V$. It therefore applies to any family $V_t$ without a common bound or a limiting operator.
\end{proof}
\section{Action gaps and polynomial estimates}\label{sec:action}
For absolutely continuous $x$ with square-integrable speed put $I(x)=\tfrac14\int_0^1\abs{\dot x}^2\,du$, and otherwise put $I(x)=\infty$. If two loops are uniformly closer than the injectivity radius, pointwise short geodesics give a free homotopy. Every union of unoriented classes is therefore open and closed.

\begin{proposition}[Closed-event upper bound]\label{ldp}
For any closed $F\subset\cL$,
\[
 \limsup_{t\downarrow0}t\log\sup_V P_{t,V}(F)\le-\inf_{x\in F}I(x).
\]
\end{proposition}
\begin{proof}
The supremum over finite partitions of $\sum_j d(x(u_j),x(u_{j+1}))^2/(4a_j)$ is $I(x)$. Indeed each sum is bounded by $I$ using Cauchy--Schwarz. If the supremum is finite, constant-speed shortest joins on refining meshes approximate $x$ uniformly and have bounded energy. Lower semicontinuity of the Dirichlet integral gives $I(x)$ at most this supremum. For the latter fact one may use finitely many short coordinate charts along $x$. Bounded energy bounds the coordinate velocities in $L^2$, their weak limits are the distributional derivatives of the uniform limit, and the metric coefficients converge uniformly. The same argument and $d(x(u),x(v))\le 2\sqrt{I(x)\abs{u-v}}$ give compact energy sublevels.

For a compact set of loops and a positive number strictly below its infimum of $I$, choose at each loop a partition whose discrete energy exceeds this number. Taking sufficiently small open balls about its checkpoints preserves the strict inequality for consecutive set distances. A finite subcover and Lemma~\ref{cylinder} bound the probability with that rate, uniformly over $V$. The zero rate follows from the probability bound by one.

To pass to a closed set, use dyadic meshes at levels $k\ge k_0\ge1$ and put $r_k=2^{-k/4}$. Cover $M$ by $O(r_k^{-d})$ balls of radius $r_k/8$. If two successive mesh values are more than $r_k$ apart, some pair of balls containing them is separated by at least $r_k/2$. Apply~\eqref{cyl} to this pair, discarding the nonnegative return cost. The probability that any edge at level $k$ fails is at most
\[
 C2^k r_k^{-2d}\exp[-2^{k/2}/(16t)].
\]
For small $t$ the polynomial in $2^k$ can be absorbed into half the exponential, and the remaining sum over $k\ge k_0$ has $t$-logarithmic upper limit at most $-c2^{k_0/2}$. The loops passing all tests form a closed set. On this set, approximating each endpoint of an interval of length at most $2^{-k}$ by successive dyadic points gives an oscillation bound $2\sum_{j>k}r_j+2r_k$. Arzelà--Ascoli gives compactness. Intersect $F$ with this compact set, bound the complement by the sum above, and let $k_0\to\infty$.
\end{proof}

Every nontrivial class has a positive length minimum. Indeed a uniformly short loop lies in a convex ball. The direct method on a closed class gives a minimizer of $I$, with minimum $A_c$ by constant-speed reparametrization and class-preserving polygonal smoothing. A minimizer is a smooth constant-speed closed geodesic. Indeed, replacing any sufficiently short arc by its constant-speed shortest join preserves the free class, including for arcs across the parameter seam. Only finitely many classes have $L_c\le L$ for a finite $L$, since their open classes cover the compact sublevel $I\le L^2/4$ and admit a finite subcover there. In particular a finite first distinguishing length is attained.

\begin{lemma}[Polynomial estimates at a length threshold]\label{polys}
\leavevmode
\begin{enumerate}
\item[\textup{(i)}] If $F$ is a union of classes with $L_c\ge L>0$, then for all small $t$,
\[
 \sup_V P_{t,V}(F)\le C t^{-N}e^{-L^2/(4t)} .
\]
\item[\textup{(ii)}] Let $\gamma$ be a minimizing geodesic of length $L>0$. For any fixed open uniform neighborhood $U$ of $\gamma$ in its class and all small $t$,
\[
 P_t(U)\ge c t^p e^{-L^2/(4t)} .
\]
\end{enumerate}
The constants may depend on the geometry and threshold, and in (ii) also on $U$.
\end{lemma}
\begin{proof}
For (i), take $a>0$ below a uniform convexity radius and a fixed number $k$ of equal time arcs with $ka^2/4>L^2/4+1$. The event that the diameter of the image of some arc is at least $a$ is closed. On a finite-energy loop in that event, Cauchy--Schwarz on the offending arc bounds $I$ from below by $ka^2/4$. Proposition~\ref{ldp} bounds its probability by $e^{-(L^2/4+1/2)/t}$ eventually. Otherwise every arc and its unique short join lie in a convex ball based at its initial point. Straightening gives a polygon in the same class and thus of length at least $L$ for a loop in $F$. Cover each vertex by balls of radius $t$, at a cost of $Ct^{-dk}$ ordered tuples. In a tuple containing such a polygon, its sum of consecutive set distances is at least $L-4kt$. The distance of any chosen two points in the corresponding balls differs from that of the polygon endpoints by at most $4t$. By Cauchy--Schwarz the exponent in~\eqref{cyl} costs at least $(L-4kt)^2/(4t)$ once $4kt<L$. The loss relative to $L^2/(4t)$ is bounded, proving (i).

For (ii), choose $a$ below both the convexity radius and a quarter of a uniform tolerance defining a ball about $\gamma$ in $U$. Make $k$ large enough that $L/k<a$ and $ka^2/4>L^2/4+1$. Put each of the $k$ cyclic checkpoints in the ball of radius $t$ at $\gamma(j/k)$, including the root. After increasing $k$ if necessary, all consecutive endpoints lie in a fixed compact set of pairs away from the cut locus. The scalar heat kernel at time $s=t/k$ is bounded below there by $c s^{-d/2}\exp[-d(y,z)^2/(4s)]$ by the relative short-time expansion with positive leading coefficient~\cite[Theorem 1.1]{ludewig}. Each $d(y,z)\le L/k+2t$. Multiply the $k$ kernel estimates, integrate volumes bounded below by $ct^d$ per vertex, and divide by $Z_\scal(t,0)=O(t^{-d/2})$ by the diagonal heat expansion. The action in the exponent is at most $(L+2kt)^2/(4t)=L^2/(4t)+O(1)$. The $k$ ball volumes, $k$ kernel prefactors, and inverse free trace together give a lower bound $c t^{d(k+1)/2}e^{-L^2/(4t)}$ for the checkpoint event. Subtract from this the unconditional probability of the closed large-oscillation event used in (i). Its strictly larger action makes it negligible even relative to that power of $t$. On what remains, the distance to $\gamma$ at any time is at most $a+t+L/k$, inside the chosen tolerance. This proves (ii) without assigning finite energy to a Brownian sample.
\end{proof}

Apply (i) to $F=\{h([x])\ne0\}$ in~\eqref{char}, using $|h|\le2$. This proves the upper bound in~\eqref{bracket} for unrestricted $V_t$, with exact blindness if $F$ is empty. No such ceiling holds for raw differences. Subtracting a constant $K$ from a potential multiplies any nonzero raw difference by $e^{tK}$.

There is also a reference-free measurement. Write $R_\tau=Z_\tau/(r Z_\scal)$ at the common $(t,V)$. All noncontractible classes have a common positive length threshold, so (i), $\chi_\tau(1)=1$ and $|\chi_\tau-1|\le2$ give $\sup_V|R_\tau-1|=o(1)$ for either connection. On a simply connected manifold $R_\tau=1$ identically. Between $R_\rho$ and $R_\sigma$ the derivative of the logarithm is thus $1+o(1)$ uniformly. Consequently
\[
 \sup_V |\log Z_\rho(t,V)-\log Z_\sigma(t,V)|=(1+o(1))D(t).
\]
The left side is $t$ times the optimized absolute free-energy difference.

\enlargethispage{1.25\baselineskip}
\section{Visiting tags that separate a length shell}\label{sec:tags}

\begin{lemma}[Spatial separation at equal action]\label{tags}
Fix a nontrivial unoriented class $c$, a minimizing geodesic $\gamma$ in it and $B>0$. There exist finitely many closed balls $K_1,\ldots,K_m$ centered on $\gamma$, with smooth nonnegative functions $v_j$ supported in $K_j$ and positive near their centers, such that $\sum_j\norm{v_j}_\infty\le B$ and
\begin{equation}\label{gap}
 \inf\{I(x):[x]\ne c,\ L_{[x]}\ge L_c,\ x([0,1])\cap K_j\ne\varnothing\ \forall j\}> A_c .
\end{equation}
If there are no equal-length competing classes, the empty list suffices.
\end{lemma}
\begin{proof}
Consider all constant-speed minimizing loops in all other unoriented classes at $L_c$. Their union $\mathcal E$ is compact as a closed subset of $\{I\le A_c\}$. No $\eta\in\mathcal E$ has image containing the image of $\gamma$. Indeed partition the domain of $\eta$ into finitely many closed regular embedded arcs. If the image of $\eta$ contained that of $\gamma$, the inverse images of these arcs under $\gamma$ would be a finite closed cover of its parameter circle. At least one contains an interval. On a smaller interval away from the endpoints of the arc, its regular embedded parametrization gives $\gamma(u)=\eta(s(u))$ with $s$ smooth. Both speeds equal $L_c>0$, so $|s'|=1$ and $s(u)=s_0\pm u$ there. Geodesic uniqueness gives agreement on the entire parameter circle. This argument respects both self-intersections and multiple covers.

For each $\eta\in\mathcal E$ choose a point of $\gamma$ at positive distance from its image. A small closed ball about this point is missed throughout an open neighborhood of $\eta$ in loop space. Compactness gives a finite subcover and the asserted balls. Take bumps small enough to meet the amplitude budget. The event in~\eqref{gap} is closed, since the class condition is a union of classes and hitting a closed set is closed for uniform convergence on the parameter circle. If its infimum were at most $A_c$, compact sublevels would give a minimizer there with $I=A_c$. Its class and energy force it to lie in $\mathcal E$, whose construction excludes this possibility.
\end{proof}

The two-tag torus example in Figure~\ref{fig:tags} shows why the joint visit, rather than either marginal, can separate competitors.
\begin{figure}[!b]
\centering
\includegraphics[width=\linewidth]{figures/tags.pdf}
\caption{Two tags separate tied unit windings on the square torus. A horizontal representative meets both supports. A straight vertical winding cannot. The points give $10^3\mathbb E_w[X_1X_2]$ ($X_j$ is time spent weighted by tag $j$), using the smooth product bumps of Section~\ref{sec:examples}, with support halfwidth $0.135$. Horizontal circles approach $10^3(\int b)^2\int b^2$, while open squares for the vertical winding approach zero. Lines only join computed points. Near-zero vertical values do not resolve a decay rate. These are moments conditional on winding, not the heat-trace contrast.}
\label{fig:tags}
\end{figure}
The balls need not be disjoint. Let $X_j(x)=\int_0^1v_j(x(u))\,du$. These functionals are continuous, and each is strictly positive at $\gamma$. Thus all have a positive lower bound on one fixed neighborhood of $\gamma$. Define the nonnegative filter, the scalar sector masses and the measured raw combination by
\begin{align}
 W_c(t,x)&=\prod_{j=1}^m (1-e^{-tX_j(x)}),&
 w_{cd}(t)&=\E_{P_t}[\one_{[x]=d}W_c(t,x)],\label{weights}\\
 T_{c,\rho}(t)&=\frac{1}{rZ_\scal(t,0)}
      \sum_{S\subseteq\{1,\ldots,m\}}(-1)^{|S|} Z_\rho(t,V_S),&
 V_S&=\sum_{j\in S}v_j.\label{filter}
\end{align}
The empty product is one. Expanding the product and using~\eqref{char} before tilting gives the exact identity
\begin{equation}\label{idfilter}
 T_{c,\rho}(t)=\sum_d\chi_\rho(d)w_{cd}(t).
\end{equation}
The sum is absolutely convergent since $\sum_dw_{cd}\le1$. Each term in~\eqref{filter} uses the \emph{same} unmasked scalar calibration. Alternating separately normalized traces would not give~\eqref{idfilter}. At zero strengths, differentiating once in each of $m$ strengths instead gives the filter $(-t)^m\prod_j X_j$ in the raw response. The finite difference in~\eqref{filter} requires no derivative data.

On a neighborhood of $\gamma$ inside $c$, $W_c\ge c_1t^m$ for $0<t\le1$. If $W_c>0$ the path visits every support, so any competing class of length at least $L_c$ contributes only on the closed event~\eqref{gap}. Lemma~\ref{polys}(ii) and Proposition~\ref{ldp} now give
\begin{equation}\label{diag}
 w_{cc}(t)\ge c_2t^{p_c} e^{-A_c/t},\qquad
 \sum_{d\ne c,\ L_d\ge L_c}w_{cd}(t)\le e^{-(A_c+\delta_c)/t}
\end{equation}
for some $p_c\ge0$, $\delta_c>0$ and all small $t$. The second estimate bounds the total competing mass. It says nothing about shorter classes, which might visit all the tags.

\begin{proof}[Proof of Theorem~\ref{main}, lower bound]
For a pair with $\ell\le L<\infty$ choose a class $c$ of length $\ell$ with $h(c)\ne0$. In~\eqref{idfilter} for the difference, all shorter coefficients are zero. By~\eqref{diag},
\[
 \left|(T_{c,\rho}-T_{c,\sigma})(t)-h(c)w_{cc}(t)\right|
 \le2e^{-(A_c+\delta_c)/t}.
\]
Eventually the measured difference has the sign of $h(c)$ and magnitude at least $\tfrac12\abs{h(c)}w_{cc}$. At least one of the component differences divided by $rZ_\scal(t,0)$ is at least $2^{-m}$ times this magnitude in absolute value. Since $0\le V_S\le B$, $Z_\scal(t,V_S)\le Z_\scal(t,0)$, so the contrast with its actual denominator is at least as large. Union all component masks over the finitely many nontrivial classes through $L$ and include the zero mask. This finite library depends on the geometry, length cutoff and amplitude budget, with fixed members at all $t$.

To obtain a cutoff for an entire rank, take a finite symmetric set of based generating loops for $\pi_1M$ with lengths at most $s$. Such generators exist by finite CW type. In $M_r(\C)\oplus M_r(\C)$ let $E_k$ be the real span of pairs $(\rho(w),\sigma(w))$ for words of length at most $k$. A plateau $E_k=E_{k+1}$ makes $E_k$ invariant under right multiplication by each generator pair, so all later spans coincide. The initial dimension is one and the ambient real dimension is $4r^2$. Hence $E_{4r^2-1}$ contains every word pair. If the real-linear difference of traces is nonzero anywhere it is nonzero on some word of length $\le4r^2-1$. Concatenating its based loops gives $\ell\le(4r^2-1)s$. The trivial group gives no distinguishable pair. This coarse bound is used only for finiteness.
\end{proof}

\begin{theorem}[Shell-by-shell recovery]\label{peel}
For the library through a fixed length $L$, the raw trace curves $Z_\rho(t,V)$ of one rank-$r$ connection, with the exact scalar normalization and sector weights on the known $M$, determine $\chi_\rho(c)$ for each $L_c\le L$. It suffices to know the traces along any sequence $t\downarrow0$. The rank-dependent design of Theorem~\ref{main} identifies the underlying real representation up to equivalence.
\end{theorem}
\begin{proof}
Start with $\chi_\rho(1)=1$. For a nontrivial shell all shorter coefficients are determined before the shell is processed. For each member of it take
\begin{equation}\label{peeling}
 \chi_\rho(c)=\lim_{t\downarrow0}
 \frac{T_{c,\rho}(t)-\sum_{L_d<L_c}\chi_\rho(d)w_{cd}(t)}
      {w_{cc}(t)} .
\end{equation}
The numerator differs from $\chi_\rho(c)w_{cc}$ by at most $e^{-(A_c+\delta_c)/t}$ by~\eqref{idfilter}--\eqref{diag} and $\abs{\chi_\rho}\le1$. Division by the lower bound in~\eqref{diag} proves the formula on every sequence. The scalar weights are defined without $\rho$, for example by scalar bridge integrals restricted to deck classes on the cover. This class-resolved calibration is distinct from measuring only the total scalar trace. The theorem neither estimates the weights from that total nor assumes they can be computed efficiently.

At the rank cutoff, equal recovered coefficients imply equality of the real traces on every word by the span argument. On the compact closure of the joint image of the two representations, equality extends by continuity. The characters of their realifications are $2\Re\Tr\rho$ and $2\Re\Tr\sigma$, not the rank-normalized $\chi$ values themselves. To see why equality implies real equivalence, complexify the real representations. The resulting representations have equal characters and hence are equivalent by compact-group character orthogonality. For clarity, an invertible complex intertwiner between complexifications of real representations has form $P+iQ$ in real bases with $P,Q$ real intertwiners. The real polynomial $\det(P+zQ)$ is not identically zero, so some real combination is invertible. Polar decomposition gives an orthogonal intertwiner. Conversely, real equivalence gives equality of all the measured traces by~\eqref{char}. For irreducible complex representations, complexifying the realification gives $\rho\oplus\bar\rho$, so the ambiguity is equivalence or complex conjugation. Independent conjugations of reducible summands can likewise be invisible.
\end{proof}

Errors in shorter coefficients can be exponentially amplified in~\eqref{peeling}. The ambiguity between different powers of one primitive orbit illustrates why the order in length matters. On a circle compare the rank-two twists with angles $\{\pi/2,-\pi/2\}$ and $\{0,\pi\}$. Their normalized real characters agree on one traversal and differ by $-2$ on two. The two traversals have exactly the same image as the one. Visitation tags alone cannot distinguish these powers by their images.
\section{One spatial shape and sampled amplitudes}

A finite linear combination of eigenfunctions cannot in general replace each compact bump by approximation in the proof of Lemma~\ref{tags}. Small fixed tails need not vanish on unwanted minimizers, and then an equal-action contribution survives. Instead we use the minimum orbit average of one function on each class. Its value can distinguish competitors even when the ranges of all orbit averages overlap.

\begin{theorem}[A finite spectral shape]\label{oneshape}
Given $M$ and $r$, or $M$ and a finite distinguishing-length ceiling $L$, there exists a real finite linear combination $f$ of scalar Laplace eigenfunctions, with $0\le f\le1$, independent of the pair and of $t,B$, such that the following holds. For each $B>0$ and each distinguishable pair in scope, set $a_j=jB/n(t)$, $0\le j\le n(t)$. In fixed time units one may take $n(t)=\lceil\log^2(1/t)\rceil$ for $0<t<e^{-1}$. Then
\[
 \lim_{t\downarrow0}4t\log\max_{0\le j\le n(t)}\diff_t(a_j f)=-\ell^2.
\]
One may instead take $n(t)=\lceil J\log(1/t)\rceil$ for a sufficiently large constant fixed by the finite design. Neither grid asserts a polynomial lower prefactor or a successful single fixed amplitude.
\end{theorem}

For a loop $x$ write $\nu_x$ for the pushforward of uniform time by $x$. Let $P_c$ be the occupation measures of the constant-speed minimizing geodesics of $c$. This set is compact, since the minimizers form a closed subset of the compact sublevel $\{I\le A_c\}$ and $x\mapsto\nu_x$ is weakly continuous. Make a finite cutoff in length, using the word bound if rank is prescribed. For distinct $c,d$ at the same length, $P_c\cap P_d=\varnothing$. Equal measures have the same support, namely the entire curve image, and the equal-speed arc argument of Lemma~\ref{tags} identifies the unoriented classes.

Fix a real Laplace eigenbasis. Its finite linear spans are uniformly dense in continuous functions, by spectral convergence of smooth functions in Sobolev norms, Sobolev embedding and uniform smooth approximation. Distinct measures therefore differ on some eigenfunction. The pairs separated by each coordinate form open subsets covering $P_c\times P_d$ for $L_c=L_d$, $c\ne d$. A finite subcover for each of finitely many pairs gives a finite vector $p(\nu)$ of eigenfunction integrals such that $D_c=p(P_c)$ and $D_d=p(P_d)$ are disjoint compact sets within each shell.

There need not be a hyperplane separating these two compact sets. Nonetheless a generic functional has different minima on them. For any pair consider $F(v)=\min_{y\in D_c\cup D_d}v\cdot y$. It is Lipschitz in $v$, hence differentiable almost everywhere. At differentiability every minimizer satisfies $y=\nabla F(v)$. To see this, use $F(v+h)\le F(v)+h\cdot y$ and take both signs of each direction. Equal minima would give distinct minimizing vectors, one in each disjoint set. Avoiding a finite union of null sets, choose $v$ such that all minima differ within each shell. Rescale and shift the corresponding sum of eigenfunctions into $[0,1]$, preserving the strict ordering. The constant is itself an eigenfunction. If no shell has distinct members through the cutoff we can take $f=0$, as the free-gate case below shows.

\begin{lemma}[Reading a separated orbit average]\label{read}
Let $0\le f\le1$ be smooth and write $X=\int f\,d\nu_x$. For the given pair, orient $h$ by a possible change of sign. Suppose a first-shell geodesic with $h>0$ has a fixed uniform neighborhood within its class where $X\le\alpha$, and that for some $\beta>\alpha\ge0$ the closed event $\{h([x])<0,\ X\le\beta\}$ has infimum action strictly greater than $A$. Then the amplitude grids in Theorem~\ref{oneshape} attain the claimed exponent for this pair, with $J$ sufficiently large. If all negative classes already have an action gap above $A$, the zero amplitude suffices.
\end{lemma}
\begin{proof}
For $u\ge0$ define the real function $G_t(u)=\E_{P_t}[h([x])e^{-uX}]$. It is the signed contrast at $V=(u/t)f$ divided using $rZ_\scal(t,0)$. In particular $\diff_t((u/t)f)\ge\abs{G_t(u)}$, since $\E_{P_t}e^{-uX}\le1$. By Lemma~\ref{polys}, the positive neighborhood has signed mass at least $ct^p e^{-A/t}$, and $\E_{P_t}\abs{h([x])}\le M_t=Ct^{-N}e^{-A/t}$. Split the negative paths according to $X\le\beta$ or $X>\beta$ and use Proposition~\ref{ldp} on the former. For all small $t$ and any $z\ge0$ we have
\[
 G_t(z)\ge c t^p e^{-A/t}e^{-z\alpha}
       - M_t e^{-z\beta}-2e^{-(A+\eta)/t}
\]
for some $\eta>0$. It would be incorrect to apply a closed-event upper bound to the set of Brownian samples whose energy exceeds $A+\eta$. The gap is a property of the low-occupation \emph{event}. Taking $z=K\log(1/t)$ with $K(\beta-\alpha)>p+N+1$ gives
\begin{equation}\label{anchor}
 G_t(z)\ge c' t^{p+K\alpha}e^{-A/t}.
\end{equation}
If all negative classes have an action gap, their entire mass is already negligible compared to the positive neighborhood at $z=0$ and no interpolation is necessary.

Put $b=tB$, $u_j=jb/n$, and evaluate the polynomial interpolant to $G_t$ on these nodes at $z\ge b$. All derivatives on the real half-line satisfy $|G_t^{(k)}(u)|\le M_t$ because $0\le X\le1$. The real Lagrange remainder at $z$ is bounded by $M_t\prod_{j=0}^n|z-u_j|/(n+1)!\le M_t z^{n+1}/(n+1)!$. This uses derivatives only between $0$ and $z$, not analytic continuation or noisy extrapolation. For the sum of the absolute extrapolation coefficients the distinct node differences give
\[
 \sum_{j=0}^n\left|\prod_{i\ne j}\frac{z-u_i}{u_j-u_i}\right|
 \le \left(\frac{zn}{b}\right)^n
            \sum_{j=0}^n\frac{1}{j!(n-j)!}
 \le\left(\frac{2ez}{b}\right)^n.
\]
Write $q=\log(1/t)$. For $n=\lceil Jq\rceil$ choose $J>eK$ with $J\log(J/(eK))>N+p+K\alpha+1$. Then $(ez/(n+1))^{n+1}=o(t^{N+p+K\alpha})$, so the remainder is less than half~\eqref{anchor} eventually. This is where using the rare distinguishing-sector mass $M_t$ rather than a uniform bound for a generic probability becomes decisive. The logarithm of the coefficient bound is $O(q^2)$, giving a sampled value at least $\exp[-A/t-O(q^2)]$. For $n=\lceil q^2\rceil$ the factorial estimate beats any fixed power of $t$, with coefficient logarithm $O(q^3)$. Both losses are $o(1/t)$ on the logarithmic scale. The nodes correspond exactly to the stated bounded potentials, and~\eqref{bracket} bounds them from above.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{oneshape}]
For the chosen spectral $f$ put $m_c=\min_{\nu\in P_c}\int f\,d\nu$. Among the classes at the first distinguishing length with $h(c)\ne0$, take $c_*$ with smallest $m_c$ and choose its sign positive. If there are opposing classes there, choose $m_{c_*}<\alpha<\beta<\min_{h(d)<0,\ L_d=\ell}m_d$. At a geodesic attaining $m_{c_*}$, continuity supplies the positive neighborhood of Lemma~\ref{read}. The negative event with $X\le\beta$ is closed. Compact energy sublevels show its infimum exceeds $A$, because otherwise there would be an equal-length negative minimizer with $X\le\beta$. If there is no opposing first-shell class, the entire negative union has a gap by the same compactness argument. This includes the case of singleton shells.

The declaration that $J$ may be fixed by the design uses finiteness. There are finitely many first shells, choices of $c_*$ and possible signs of their coefficients through the cutoff. Choose the two thresholds within their finite extremal gaps, and choose each positive neighborhood and its polynomial power before the coefficient magnitudes are given. The upper packet exponent depends only on $M,\ell$. For each sign pattern the larger closed event $\{X\le\beta\}$ intersected with the union of all longer classes and the opposing classes on the shell still has an action gap. Thus the bound does not require listing the signs at lengths beyond the cutoff. Hence one may take the largest needed $K,J$ over the finite choices, adjusting $J$ after $K$. The small nonzero value of $h(c_*)$ may postpone the onset in $t$, but does not change the powers in the remainder test.
\end{proof}

\paragraph{A shape tailored to a specified pair.}
There is a simpler geometric alternative when designing for a known pair. Pick a positive first-shell geodesic $\gamma$ and put $S=\gamma([0,1])$. No negative minimizer of length $\ell$ can be \emph{contained in} $S$ by the equal-speed arc argument, now applied in the opposite direction to Lemma~\ref{tags}. Compactness shows that some closed metric neighborhood of $S$ contains no such minimizer. Otherwise take minimizing loops in neighborhoods shrinking to $S$ and pass to a limit. Choose a smooth $0\le f\le1$ vanishing on an open neighborhood of $S$ and positive outside the chosen closed neighborhood. Every negative first-shell minimizer has positive average of $f$. Their compact family has a strictly positive minimum average if it is nonempty. Thus a positive neighborhood has $X=0$, and for some $\beta>0$ the closed event $\{h<0,X\le\beta\}$ has an action gap. Lemma~\ref{read} gives the bounded-amplitude exponent on this fixed shape. Alternatively, if strength is unrestricted, take $z=1/t$ in the proof, hence $V=f/t^2$. Positive paths with $X=0$ retain the polynomial lower bound, while the two negative contributions have a strict exponential loss. Neither construction needs a tube with embedded central curve. The grid is an existence and readout bound, not a numerically stable extrapolation procedure.
\section{Examples and limits of the measurements}\label{sec:examples}

\paragraph{A square torus with invisible individual tags.}
On the unit flat square torus put phases $(\theta,0)$ on one line bundle and $(0,\theta)$ on the other, $\cos\theta\ne1$. For a smooth even nonnegative nonzero periodic function $b$ supported within radius $\delta<1/4$ of zero, put
\[
 v_1(x,y)=b(x)b(y),\qquad v_2(x,y)=b(x-1/2)b(y).
\]
Coordinate exchange about its center preserves each individual mask and interchanges the twists. At every time and every strength the unmasked difference and both single-tag differences are zero. A horizontal shortest orbit can visit both supports with no action surcharge. On a vertical unit winding visiting both, the lifted path has total horizontal variation at least $2(1/2-2\delta)$ and total vertical variation at least one. The triangle inequality for the integral of $(|\dot x|,|\dot y|)$ gives
\[
 I\ge\tfrac14\big[1+4(1/2-2\delta)^2\big]>\tfrac14 .
\]
This bound concerns the rate functional. Every winding outside the zero and four unit axis sectors has action at least $1/2$. Their combined free mass is $O(e^{-1/(2t)})$ by summing the Gaussian lattice weights. Bounded nonnegative masks cannot increase this tail in common free calibration.

In the free winding sector $w$, a lifted loop has the form $z+uw+\sqrt{2t}\,B^{\rm br}(u)$, with uniform root $z$ and standard Euclidean Brownian bridge $B^{\rm br}$. In the straight horizontal limit, both tag occupations are $(\int b)b(z_y)$. In the vertical limit their product vanishes by disjointness of the $x$ supports. Since $0\le(1-e^{-t X_j})/t\le X_j$, dominated convergence applies. Including the two orientations, the commonly calibrated mixed signed contrast has leading term
\[
 2(\cos\theta-1)\left(\int b\right)^2\int b^2\ 
 t^2 e^{-1/(4t)} .
\]
Here the integrals are on the unit circle, and the scalar free winding sum tends to one in units of the zero-winding term. For the plotted control, $\delta=0.135$ and on the centered period $b(y)=\exp[1-(1-(y/\delta)^2)^{-1}]$ for $|y|<\delta$, with $b=0$ elsewhere. At $t=0.00025$ the computed horizontal mixed moment is $0.00348749$ versus the limit $0.00352424$. The vertical value is below numerical resolution. A separate finite-strength check at $t=0.008$ gave $0.002785\pm0.000038$ for the difference of the horizontal and vertical expectations of the two-tag filter divided by $t^2$ (32,768 paired bridges, 96 slices, one standard error). This samples the first shell conditionally, not the rare winding probability. In this example the joint mask alone gives exactly the mixed difference in common calibration, because all other differences vanish. Replacing the denominator by its actual scalar trace does not change the leading term, since the bounded gate tilts by $1+O(t)$.

A one-axis mask also illustrates the difference between polynomial and exponential loss. Take $V(y)=\cos(2\pi y)$ (a constant may be added). In any winding, the mean integrated cosine is zero after averaging the root. In a horizontal unit winding its mean square tends to $1/2$, whereas in a vertical one the straight-orbit average vanishes. Boundedness gives a uniform third-order Taylor remainder for the tilted weight. The masks therefore change the horizontal and vertical contributions by relative factors $1+t^2/4+o(t^2)$ and $1+o(t^2)$ respectively. The resulting absolute contrast is asymptotic to $(1-\cos\theta)t^2e^{-1/(4t)}/2$. For instance, at $\theta=1.2$ and $t=0.008$ the computed contrast was $5.108\times10^{-19}$ (changing the Fourier truncation from $\pm18$ to $\pm21$ changed it by less than $2\times10^{-31}$ relatively). The supplement includes the seeded bridge and Fourier calculations and their outputs.

\paragraph{A bandwidth obstruction and a successful oblique mode.}
Consider the rectangular torus with side lengths $L_x,L_y$ and flux pairs $(a,b)$ and $(a,-b)$ with $\sin a\sin b\ne0$. In winding $(m,n)$ the real character difference is $-2\sin(ma)\sin(nb)$. The shortest distinguishing length is $\sqrt{L_x^2+L_y^2}$. Below scalar spectral cutoff $(2\pi/L_y)^2$ all masks are independent of $y$. For any separable potential $U(x)+V(y)$ the trace factors into one-dimensional traces. The $x$ factors coincide and the $y$ twists are conjugate, so the difference is exactly zero at every temperature and every amplitude. Thus a user-specified insufficient bandwidth can fail completely.

On the unit square a single diagonal mode succeeds for this same pair. Put $f=(1+\cos(2\pi({x-y})))/2$, and take any fixed amplitude $a_0>0$. Discard the constant part, which has identical Boltzmann factor in all traces. For $w_+=(1,1)$ and $w_-=(1,-1)$ the centered occupation of $f$ has mean zero by the uniform root. Its second-moment difference in the two sectors equals
\[
 \frac18\int_0^1(1-\cos(4\pi s))e^{-8\pi^2 t s(1-s)}\,ds\ \longrightarrow\ \frac18 .
\]
Figure~\ref{fig:oblique} contrasts the two directions for this mode.
\newpage
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/oblique.pdf}
\caption{The mask $f=(1+\cos 2\pi(x-y))/2$ is constant along the solid $(1,1)$ representative. The dashed $(1,-1)$ representative traverses its full range. Opposite edges of the square are identified. The four dots evaluate the displayed second-moment difference by quadrature, including the average over a uniform root. The dashed horizontal line is the analytic limit, not a fit.}
\label{fig:oblique}
\end{figure}
Indeed averaging the product of two cosines over the root leaves half the cosine of the phase increment. The increment of the projected bridge at a separation $s$ has variance $4ts(1-s)$, while the drift of $x-y$ is zero for $w_+$ and two for $w_-$. Integrating over both times gives the displayed integral by the symmetry $s\leftrightarrow1-s$. Opposite orientations have the same weights. The two unoriented oblique classes have character differences $-2\sin a\sin b$ and $+2\sin a\sin b$ respectively. The opposite first-shell characters cancel the constant term. The two orientations per class and the Taylor factor $a_0^2t^2/2$ multiply the moment difference above. The bounded Taylor remainder is $O(t^3)$ within a winding, the axis characters vanish in the difference, and the Gaussian sum over longer windings is exponentially smaller. Thus the signed normalized contrast in the stated order is asymptotic to
\[
 -\tfrac14 a_0^2\sin a\sin b\ t^2e^{-1/(2t)} .
\]
One successful fixed amplitude here is not a general fixed-amplitude theorem.

\paragraph{Words beyond the generators.}
For a non-Abelian algebraic control take the free group on three generators. Let $i,j\in SU(2)$ be quaternion units with $k=ij$. Assign $(i,j,k)$ in one representation and $(i,j,-k)$ in the other. All one-letter traces vanish. A two-letter word in different units has zero trace, while with the same unit the sign change cancels. This includes inverses because the inverse of a unit here is its negative. Yet the three-letter product has traces $-2$ and $2$. Thus inspecting individual generators and all pairs need not detect the character difference. Word length in this example is not a substitute for metric length in Theorem~\ref{main}.

\newpage
\paragraph{What the protocol assumes.}
Scalar gates do not prepare or resolve internal states. The arguments do not cover time-dependent potentials. Different generators on the arcs would destroy the common trace in Lemma~\ref{cylinder}. The checkpoint bound need not compare an event to its probability with the gate switched off, and it is not a pinned-basepoint inequality. A finite design may use narrow supports and all $2^m$ subset masks for a class. A finite spectral bandwidth is proved to exist, not bounded numerically in terms of rank or injectivity radius here. No universal sharp polynomial prefactor, finite-noise reconstruction, one-temperature uniqueness or changes of an unknown metric are asserted.

\enlargethispage{1.2\baselineskip}
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 Ultra and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}